\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The Exact Randomized Turn-Cost Frontier for Star Search},
  pdfauthor={Yiheng Fang}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\cost}{\operatorname{cost}}
\newcommand{\astar}{\alpha_*}

\title{The Exact Randomized Turn-Cost Frontier for Star Search}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A searcher looks for a target at unknown distance \(D>0\) on one of
\(m\ge 2\) rays. Each unsuccessful excursion costs its round-trip
distance plus a fixed charge \(d>0\). We determine the least \(b\)
for which a randomized search guarantees expected cost at most
\(cD+bd\) against every fixed target. Write
\(P_m(r)=\sum_{j=0}^{m-1}r^j\), and let \(r_m\) minimize
\(P_m(r)/\ln r\) over \(r>1\). For \(1<r\le r_m\), the optimal
coefficient at \(c=1+2P_m(r)/(m\ln r)\) is
\((P_m(r)-m)/(m\ln r)\). A randomly shifted geometric search in
rescaled coordinates attains the bound. Below the slope at \(r_m\)
no finite additive term suffices. For each interior slope we construct
an auxiliary distribution on search thresholds under which every
fixed phase of the geometric search is optimal. Convexity of the
survival function above its boundary atom permits a
reduction to cyclic search, and a telescoping potential gives the
exact expected cost. The lower bound allows adaptive choices of both
rays and excursion lengths.
\end{abstract}

\noindent\textbf{Key words.}
Online search, competitive analysis, randomized algorithms, cow-path
problem, turn costs.

\section{Introduction}

A fixed cost for turning around changes the role of short excursions
in search. On a star, a searcher can inspect a neighborhood of the
origin on every ray at arbitrarily small travel cost. Even for a
target in that neighborhood, however, the searcher may have to pay
for several unsuccessful excursions. Longer initial excursions reduce
the number of turns needed to reach distant targets, at the expense
of nearby ones. We determine the exact tradeoff between these two
costs for randomized search.

\paragraph{Model.}
The searcher starts at the common origin of \(m\ge 2\) infinite rays,
where \(m\) is an integer. An oblivious adversary chooses a ray
\(k\in\{1,\ldots,m\}\) and a distance \(D>0\). On each excursion
the searcher chooses a ray and a radius \(x\ge 0\). If the ray is
\(k\) and \(x\ge D\), the search ends upon reaching the target and
the excursion costs \(D\). Otherwise the searcher returns to the
origin and pays \(2x+d\), where \(d>0\) is known. A search that never
finds the target has infinite cost. The choices may depend measurably
on the entire finite history and on a private random seed independent
of the target.

For a strategy \(\mathcal A\), let \(\cost_{\mathcal A}(k,D)\)
denote the total cost. At a prescribed multiplicative coefficient
\(c\in\mathbb R\), define
\[
 B_m(c)=\inf\bigl\{b\in\mathbb R:
    \exists\,\mathcal A\ \ \forall\, k\ \ \forall\,D>0,\quad
    \E\cost_{\mathcal A}(k,D)\le cD+bd\bigr\},
\]
where \(k\) ranges over the rays and the empty infimum is \(+\infty\).
Measuring distances in units of \(d\) shows that the value is independent
of \(d\). We call the graph of the finite values of \(B_m\) the
turn-cost frontier.

\begin{theorem}\label{thm:main}
For \(r>1\), put
\[
 P_m(r)=\sum_{j=0}^{m-1}r^j,\qquad
 c(r)=1+\frac{2P_m(r)}{m\ln r},\qquad
 b(r)=\frac{P_m(r)-m}{m\ln r}.
\]
There is a unique minimizer \(r_m>1\) of \(P_m(r)/\ln r\).
The function \(c(r)\) decreases strictly from \(+\infty\) to
\(c(r_m)\) on \(1<r\le r_m\). For every \(d>0\),
\begin{equation}\label{eq:frontier}
 \boxed{\displaystyle
 B_m\!\left(1+\frac{2P_m(r)}{m\ln r}\right)
   =\frac{P_m(r)-m}{m\ln r}}\qquad (1<r\le r_m).
\end{equation}
At each such \(r\), a strategy attains expected cost
\(c(r)D+b(r)d\) for every target. For \(c<c(r_m)\) we have
\(B_m(c)=+\infty\).
\end{theorem}

For example, on the line (\(m=2\)), the critical base solves
\(r_2\ln r_2=1+r_2\). At the smallest possible multiplicative
coefficient \(1+r_2\), the exact additive cost is
\[
 \frac{r_2-1}{2\ln r_2}\,d .
\]
The remaining points of the line-search frontier use the same formula
with smaller bases \(r\) and multiplicative coefficient
\(1+(1+r)/\ln r\).

\paragraph{Prior work.}
In classical star search, Kao, Reif, and Tate introduced the
randomized geometric strategy SmartCow
\cite[Theorem~3.1]{KRT96}. Their analysis gives the exact expected
distance, including a constant term that matters here. Kao, Ma,
Sipser, and Yin proved the matching lower bound for one searcher
on any number of rays \cite[Theorem~3.3]{KMSY98}. Thus \(c(r_m)\)
is the classical optimal randomized competitive ratio. Ma and Yin
\cite[Sections~4--6]{MY26} give a detailed proof of the cyclic
reduction used in that lower bound. For a particular power-law
distribution on distances, they show that a cyclic search minimizes
the expected competitive ratio.

Demaine, Fekete, and Gal \cite{DFG06} determined the optimal
deterministic star-search bound with turn costs. For randomized
search on the line, they showed that allowing an additive term
preserves the classical optimal multiplicative coefficient. They
asked for the optimal additive coefficient and its tradeoff with
the multiplicative coefficient \cite[Section~5]{DFG06}.
Theorem~\ref{thm:main} answers both questions on the line and
determines the tradeoff for every finite number of rays.

\paragraph{Approach.}
An affine change of distance makes each failed excursion cost its
new radius in units of \(d\). SmartCow in these coordinates gives the entire
upper bound (Section~\ref{sec:upper}). The main issue is to prove
that a searcher who can change the ray order after each failure
cannot improve the additive term. For each interior parameter \(r\)
we construct an auxiliary distribution on thresholds whose mean is
determined by the tangent to the proposed frontier
(Section~\ref{sec:law}). Under this distribution, every geometric
plan with base \(r\), fixed cyclic order, and fixed phase minimizes
expected cost.

We prove this last assertion in two steps. First, we adapt the
exchange argument of Ma and Yin to a survival function that is
convex to the right of a boundary atom. A one-sided variation of a
single excursion suffices to rule out every adjacent decrease in
an optimal plan (Section~\ref{sec:order}). Second, we use the
integral equation for the distribution to decompose the cost of a
cyclic step into a potential drop and nonnegative terms that vanish
at geometric radii (Section~\ref{sec:potential}). The means of
these distributions diverge as \(r\) increases to \(r_m\). This
gives both the bound at the critical slope and the impossibility
result below it (Section~\ref{sec:finish}). The same means determine
the derivative of the frontier (Corollary~\ref{cor:shape}).

\section{Normalization and the geometric upper bound}\label{sec:upper}

For a fixed \(r>1\) use the notation
\[
 L=\ln r,\qquad P=P_m(r),\qquad A=\sum_{j=1}^{m-1}j r^j,\qquad
 \alpha(r)=\frac{c(r)-1}{2}=\frac{P}{mL}.
\]
Regarding \(P\) and \(A\) as functions of \(L\), we have
\begin{equation}\label{eq:base}
 \frac{d}{dL}\frac{P}{L}=\frac{LA-P}{L^2},\qquad
 \frac{d}{dL}(LA-P)=L\sum_{j=1}^{m-1}j^2 e^{jL}>0 .
\end{equation}
The numerator \(LA-P\) starts at \(-m\) at \(L=0\) and tends to
\(+\infty\), as is seen from its highest exponential term. Its
unique zero gives the minimizing base \(r_m\). Since \(P/L\)
diverges as \(L\downarrow0\), this proves the slope range in
Theorem~\ref{thm:main}.

\subsection{Representing adaptive strategies}
For a target at distance \(D\) and an excursion of radius \(x\), set
\[
 y=1+\frac{2D}{d},\qquad z=1+\frac{2x}{d}.
\]
A failed excursion costs \(dz\). Let \(H(k,y)\) be the sum of the
normalized radii of the failed excursions before the first hit on
ray \(k\) at threshold \(y\), with value \(+\infty\) in the absence
of a hit. The total cost equals \(D+dH(k,y)\). Thus, writing
\(\alpha=(c-1)/2\), the performance requirement becomes
\begin{equation}\label{eq:guarantee}
  \E H(k,y)\le \alpha(y-1)+b
  \qquad (k\in\{1,\ldots,m\},\ y>1).
\end{equation}

Fix the random seed and follow the decisions the strategy makes
when every excursion fails. The resulting sequence determines the
cost for every target. Indeed, until the first hit the observations
are precisely those failures, so induction gives the same decisions
up to and including the hitting step.

Suppose \eqref{eq:guarantee} holds with finite constants. Intersect
the probability-one events of finite success for every ray and every
integer threshold \(y\ge 2\). On this event the sequence reaches
arbitrarily large radii on each ray. It cannot terminate or take an
infinite excursion after a finite prefix, since a sufficiently large
integer target on a different ray would still be unfound. On the
exceptional null set we may substitute a fixed cyclic search with
radii tending to infinity. Denote the resulting sequence by
\((k_i,z_i)_{i\ge0}\). Then
\begin{equation}\label{eq:meas}
 H(k,y)=\sum_{i\ge0} z_i
   \prod_{\ell=0}^{i}\ind\{k_\ell\ne k\ \text{or}\ z_\ell<y\}.
\end{equation}
The product charges step \(i\) exactly when the target remains
unfound through that step. This expression is jointly measurable
in the seed, \(k\), and \(y\), and is nondecreasing in \(y\) for
each seed and ray.

\subsection{A strategy attaining the proposed cost}
Choose a uniformly random permutation of the rays and repeat it
cyclically. Independently draw \(U\) uniformly on \([0,1)\). At
step \(i\ge0\), use
\begin{equation}\label{eq:plan}
 z_i=r^{i+U},\qquad x_i=\frac d2\bigl(r^{i+U}-1\bigr).
\end{equation}
The phase \(U=0\) has probability zero, so the strategy can also
be implemented with strictly positive radii.

Fix \(k\) and \(t=\log_r y>0\). Conditional on \(U\), the steps
through \(i\) with radius at least \(y\) form a suffix. If its
length is \(q\), it visits \(\min(q,m)\) distinct rays. By symmetry
the conditional probability that the target remains unfound is
\[
 1-\frac{\min(q,m)}m
   =\frac1m\sum_{h=0}^{m-1}\ind\{i+U-h<t\}.
\]
Indeed, \(h\) indexes steps backwards from \(i\), and \(h>i\)
always gives a true indicator because \(U<1\). Integrating the
charge for each step over \(U\) and joining the intervals
\([i,i+1)\) with \(s=i+U\) gives
\begin{align}
 \E H(k,y)
 &=\frac1m\sum_{h=0}^{m-1}\int_0^{t+h}r^s\,ds \notag\\
 &=\frac{Py-m}{mL}
  =\alpha(r)(y-1)+b(r). \label{eq:phase}
\end{align}
The interchange of sums and integrals follows from nonnegativity.
In classical search with radii \(z_i\) the distance traveled would
be \(y+2H(k,y)\), recovering the expectation in the proof of
\cite[Theorem~3.1]{KRT96}. Here \eqref{eq:phase} gives the required
upper bound for the full range \(1<r\le r_m\).

\section{A distribution on target thresholds}\label{sec:law}

Fix \(1<r<r_m\), so \(P-LA>0\). To see how to choose a
distribution for a lower bound, take a uniform ray \(K\) and an
independent threshold \(Y\) of finite mean \(M\). For the moment
suppose \(Y>1\) almost surely. If every deterministic plan has
\(\E H(K,Y)\ge h\), averaging \eqref{eq:guarantee} over the targets
forces \(b\ge h-\alpha(M-1)\). By \eqref{eq:phase}, the line
\(b=h-\alpha(M-1)\) lies below or on the proposed curve in the
\((\alpha,b)\)-plane. If the bound is sharp at an interior point,
the line must be tangent there. Differentiating gives
\begin{equation}\label{eq:tangent}
 \frac{db(r)/dL}{d\alpha(r)/dL}
 =\frac{LA-P+m}{LA-P}
 =1-\frac{m}{P-LA}.
\end{equation}
This suggests the mean \(M=m/(P-LA)\). With this mean, equality
in the averaged bound requires
\begin{equation}\label{eq:targetvalue}
 h=\alpha(r)(M-1)+b(r)=\frac{PM-m}{mL}=\frac{AM}{m}.
\end{equation}

We construct a distribution with this mean by multiplying a random
number of independent factors. The resulting law has an atom at
\(1\). For the deterministic optimization we assign threshold \(1\)
to a specified ray and count its first visit as a hit, even at
normalized radius \(1\). Section~\ref{sec:finish} transfers the
bound to admissible targets by shifting the threshold upwards.
The integral equation below is chosen so that the \(m-1\) rescaled
tail integrals in the potential argument sum to a function of the
unscaled tail and survival probability at the new radius
(see \eqref{eq:sumV}).

\begin{lemma}\label{lem:law}
There is a random variable \(Y\ge1\) with survival function
\(S(y)=\Prob(Y>y)\) equal to \(1\) for \(0\le y<1\) and satisfying
\begin{equation}\label{eq:balance}
  PyS(y)=\sum_{j=1}^{m-1}r^j\int_{y/r^j}^{y} S(t)\,dt
  \qquad (y\ge1).
\end{equation}
Its atom at \(1\) has mass \(m/P\), and
\begin{equation}\label{eq:mean}
 M=\E Y=\int_0^\infty S(t)\,dt=\frac{m}{P-LA}.
\end{equation}
The function \(S\) is strictly positive at every finite argument
and is continuous and convex on \([1,\infty)\). For \(a>b\ge1\),
\begin{equation}\label{eq:convex}
 S(b)-S(a)\le(a-b)(-S'_+(b)),\qquad -S'_+(b)>0 .
\end{equation}
\end{lemma}

\begin{proof}
Start with product \(1\). At each independent trial stop with
probability \(m/P\). The other outcomes are pairs \((j,u)\) with
\(1\le j\le m-1\) and \(r^{-j}\le u\le1\), with probability
density \(r^j\,du/P\) for each \(j\). Their total mass is
\(\sum_{j=1}^{m-1}(r^j-1)/P=1-m/P\). On such an outcome multiply
the product by \(1/u\) and repeat. Stopping occurs almost surely.
Let \(Y\) be the final product. Only immediate stopping contributes
positive mass at \(1\). For any \(1<v<r\), the event \(j=1\),
\(u\le1/v\) has positive probability. Arbitrarily long runs of
this event give \(\Prob(Y>y)>0\) for every finite \(y\).

The contribution to \(\E Y\) from exactly \(n\) multiplications
followed by stopping is
\[
 \frac mP\left(\sum_{j=1}^{m-1}\frac{r^j}{P}
       \int_{r^{-j}}^1\frac{du}{u}\right)^n
 =\frac mP\left(\frac{LA}{P}\right)^n .
\]
Since \(LA<P\), summing over \(n\ge0\) gives \eqref{eq:mean} by
the tail integral formula. For \(y\ge1\), conditioning on the
first trial gives
\[
 PS(y)=\sum_{j=1}^{m-1}r^j\int_{r^{-j}}^1 S(yu)\,du.
\]
Substitution of \(t=yu\) proves \eqref{eq:balance}.

Because \(S\) is bounded, the right side of \eqref{eq:balance} is
Lipschitz on compact intervals. Dividing by \(Py\) gives local
Lipschitz continuity on \([1,\infty)\), including continuity from
the right at \(1\). Right differentiation of \eqref{eq:balance}
uses only right continuity of \(S\), even when \(y/r^j=1\). It yields
\begin{equation}\label{eq:right}
 -S'_+(y)=\frac{S(y)+\sum_{j=1}^{m-1}S(y/r^j)}{Py}
 \qquad (y\ge1).
\end{equation}
The right side is positive and nonincreasing. On every compact
subinterval of \([1,\infty)\), differences of \(S\) are integrals
of its almost-everywhere derivative, which agrees there with the
right derivative. Thus \(S\) is convex on this interval, and
integrating \eqref{eq:right} from \(b\) to \(a\) proves
\eqref{eq:convex}.
\end{proof}

\section{Optimal ray orders for the threshold distribution}\label{sec:order}

Let \(K\) be uniform on the rays and independent of \(Y\) from
Lemma~\ref{lem:law}. Consider any deterministic infinite sequence
of rays and finite radii \(z_i\ge1\). The \emph{frontier} of a
ray is the largest normalized radius used on it so far, or \(0\)
if the ray has yet to be visited. Write \(f_{i,k}\) for the
frontier of ray \(k\) just \emph{after} step \(i\). Then
\begin{equation}\label{eq:J}
 J:=m\,\E_{K,Y} H(K,Y)=\sum_{i\ge0}z_i C_i,\qquad
 C_i=\sum_{k=1}^m S(f_{i,k}).
\end{equation}
Indeed, conditional on \(K=k\), step \(i\) is charged exactly when
\(Y>f_{i,k}\). This also holds for \(Y=1\) by the first-visit
convention. Summing nonnegative charges gives \eqref{eq:J} even
for infinite cost. If \(J<\infty\), every frontier tends to infinity,
since a bounded frontier would contribute a fixed positive amount
to every \(C_i\) and \(z_i\ge1\).

\begin{lemma}\label{lem:exist}
The minimum of \(J\) over deterministic plans exists and is finite.
\end{lemma}

\begin{proof}
Fix a cyclic order and a phase \(0\le U<1\) in \eqref{eq:plan}.
For \(y\ge1\) let \(n\) be the first index with \(z_n\ge y\).
Then \(z_n<ry\), since \(z_0<r\) if \(n=0\) and \(z_{n-1}<y\)
otherwise. The steps from \(n\) to \(n+m-1\) visit every ray.
Consequently
\begin{equation}\label{eq:finite}
 H(k,y)\le\sum_{\ell=0}^{n+m-2}r^{\ell+U}
  =\frac{z_{n+m-1}-r^U}{r-1}<\frac{r^m y}{r-1}.
\end{equation}
The mean in \eqref{eq:mean} is finite, so this plan has finite \(J\).

Choose a minimizing sequence of plans with \(J\le F<\infty\).
Suppose \(R\) bounds all radii before step \(i\) in these plans.
Since \(m\ge2\), step \(i\) leaves at least one other frontier
unchanged. Its contribution to \(C_i\) is at least \(S(R)>0\).
Thus \(z_i\le F/S(R)\). Starting with \(R=0\) and replacing \(R\)
by \(\max\{R,F/S(R)\}\) at each step bounds every fixed coordinate
uniformly over the sequence.

By diagonal extraction we can assume that at each fixed step the ray
is eventually constant and the radius converges to a finite value
at least \(1\). Every finite prefix cost converges to the corresponding
cost of the limit plan. In fact, once the ray choices in the prefix
are fixed, each frontier is either identically zero or a maximum of
finitely many radii in \([1,\infty)\), where \(S\) is continuous.
For every prefix length the limit cost of that prefix is at most
\(\inf J\), by comparison with the full costs along the sequence.
Taking the supremum over prefix lengths proves attainment.
\end{proof}

\begin{lemma}\label{lem:cyclic}
Every minimizing plan has globally nondecreasing radii. There is a
minimizer that repeats a fixed permutation of the rays.
\end{lemma}

\begin{proof}
We adapt the deletion, variation, and adjacent exchange arguments of
Ma and Yin \cite[Sections~4--5]{MY26}. The variation below uses only
the right derivative of \(S\). This allows us to treat an excursion
of radius \(1\) and a radius at a corner of \(S\) in the same way.

Fix a minimizer. Every step strictly increases the frontier on its
own ray. Removing a redundant step would save a strictly positive
term in \eqref{eq:J} while leaving every later frontier unchanged.

\smallskip
\noindent\emph{The decrease in survival at a single step.}
Consider a step of radius \(b\) on a ray with preceding frontier
\(q<b\), where \(q=0\) is allowed. Let \(C\) be the sum of the
survivals just after this step. Let \(T\) be the sum of radii of
all steps strictly between this step and the next visit to its ray.
That visit exists by finiteness of \(J\) and has radius greater
than \(b\). Deleting the step saves \(bC\) and increases the
intervening cost by \(T(S(q)-S(b))\). At the next visit the two
plans again have identical frontiers after the step, so the charge
for that visit is unchanged. Optimality gives
\begin{equation}\label{eq:delete}
 T(S(q)-S(b))\ge bC>0 .
\end{equation}
In particular \(T>0\).

Now increase \(b\) to \(b+h\), with \(h>0\) small enough to stay
below the next radius on this ray. The exact change in \(J\) is
\[
 hC+(b+h+T)\bigl(S(b+h)-S(b)\bigr).
\]
It is nonnegative. Dividing by \(h\) and taking the right limit
gives \(C\ge(b+T)(-S'_+(b))\). By \eqref{eq:delete} and
\eqref{eq:right},
\begin{equation}\label{eq:strict}
 S(q)-S(b)\ge\frac{bC}{T}
 \ge b\left(1+\frac bT\right)(-S'_+(b))
 >b(-S'_+(b)).
\end{equation}

\smallskip
\noindent\emph{Exchanging an adjacent decrease.}
Suppose two consecutive radii are \(a>b\), with \(b\) the step
just considered. Their rays, say \(R,Q\) in that order, are distinct
because visits on the same ray strictly increase. Write \(p\) for
the preceding frontier of \(R\) and \(W\) for the sum of the
survivals on the other \(m-2\) rays.

Use radius \(b\) on \(R\) and then \(a\) on \(Q\), and transpose
the labels \(R,Q\) in every subsequent step. The new frontiers on
\(R,Q\) after the pair are \((\max\{p,b\},a)\), since \(q<b<a\).
They dominate the transposed original pair \((b,a)\)
coordinatewise. Taking maxima with the same future radii in the
transposed labeling preserves this domination. Hence all subsequent
charges are no larger, even if the new first step is redundant.

Denote the costs of the original and modified pairs by \(J_{ab}\)
and \(J_{ba}\). Using the frontiers after each step gives
\begin{align*}
 J_{ab}&=a(W+S(a)+S(q))+b(W+S(a)+S(b)),\\
 J_{ba}&\le b(W+S(b)+S(q))+a(W+S(a)+S(b)).
\end{align*}
It follows that
\begin{align*}
 J_{ab}-J_{ba}
 &\ge(a-b)(S(q)-S(b))-b(S(b)-S(a))\\
 &\ge(a-b)\bigl(S(q)-S(b)-b(-S'_+(b))\bigr)>0,
\end{align*}
where the last line uses convexity in \eqref{eq:convex} and the
strict inequality in \eqref{eq:strict}. This contradicts minimality
and rules out every adjacent decrease.

\smallskip
\noindent\emph{Choosing a cyclic order.}
Keep the nondecreasing sequence of radii and repeat any fixed
permutation of the rays. After each step the cyclic frontiers
consist of the \(m\) largest entries, with multiplicity, among the
radii so far and \(m\) initial zeros. These are the last \(m\)
radii, padded with zeros if necessary, since the corresponding
visits are on distinct rays. Every plan using the same radii takes
its frontiers from this same collection of entries, one maximum
per visited ray and zeros for unvisited rays. Its sorted frontiers
are coordinatewise at most the sorted cyclic frontiers. Since \(S\)
is nonincreasing, the cyclic plan has no larger cost at any step.
\end{proof}

\section{The cost of an optimal cyclic search}\label{sec:potential}

For the distribution of Lemma~\ref{lem:law} define
\[
 V(y)=\int_y^\infty S(t)\,dt,\qquad
 G(y)=V(y)+yS(y),\qquad V_j(y)=r^jV(y/r^j)
\]
for \(y\ge0\) and \(1\le j\le m-1\). These functions are finite
by \eqref{eq:mean}. The quantity \(G(y)\) is the contribution of
\(\{Y>y\}\) to the mean of \(Y\).

In a cyclic geometric search, the radius \(z\) of the current
excursion is \(r^j\) times the radius used \(j\) steps ago. For a
ray with that earlier radius \(y\), we would like to bound its
charge \(zS(y)\) with equality when \(z=r^j y\). The rescaled tail
integral \(V_j\) gives precisely this comparison. For \(y,z\ge0\),
\begin{align}
 zS(y)+V_j(z)-r^jG(y)
 &=\int_{r^j y}^{z}\bigl(S(y)-S(t/r^j)\bigr)\,dt
 \ \ge0. \label{eq:compare}
\end{align}
For \(z\ge r^j y\) the integrand is nonnegative, and for
\(z<r^j y\) it is nonpositive on the reversed interval. This argument
also applies across the jump at \(1\).

To sum \eqref{eq:compare} over the other rays we need the total of
the functions \(V_j\) at the new radius. This is where the choice
of distribution enters. For \(z\ge1\), \eqref{eq:balance} gives
\begin{align}
 \sum_{j=1}^{m-1}V_j(z)
 &=(P-1)V(z)+\sum_{j=1}^{m-1}r^j\int_{z/r^j}^{z}S(t)\,dt \notag\\
 &=(P-1)V(z)+PzS(z) \notag\\
 &=(P-1)G(z)+zS(z). \label{eq:sumV}
\end{align}
Thus the sum accounts for the new frontier and for the charge on
the ray just visited.

\begin{proposition}\label{prop:bayes}
Every deterministic plan satisfies \(J\ge AM\). Equality holds
for every fixed cyclic order and every fixed phase \(U\in[0,1)\)
in \eqref{eq:plan}.
\end{proposition}

\begin{proof}
Lemmas~\ref{lem:exist} and~\ref{lem:cyclic} reduce the lower bound
to a nondecreasing cyclic minimizer. Consider any nondecreasing
cyclic plan with finite \(J\). Before a step, list its frontiers
\(\boldsymbol y=(y_1,\ldots,y_m)\) in order of upcoming visits.
Initially they are all zero. A step of radius \(z\) changes the list
to \(\boldsymbol y'=(y_2,\ldots,y_m,z)\), since \(z\) is at least
every previous radius.

The frontier in slot \(i\ge2\) moves to slot \(i-1\). To make its
contribution to the potential drop equal \(r^{m-i+1}G(y_i)\), set
\[
 \Phi(\boldsymbol y)=\sum_{i=1}^{m} w_i G(y_i),\qquad
 w_1=0,\qquad w_i-w_{i-1}=r^{m-i+1}\quad(2\le i\le m).
\]
In particular \(w_m=P-1\). Write \(j_i=m-i+1\) for \(2\le i\le m\),
let \(\Delta J\) denote the charge of this step in \eqref{eq:J},
and write \(\Delta\Phi=\Phi(\boldsymbol y')-\Phi(\boldsymbol y)\).
Using \eqref{eq:sumV} and then \eqref{eq:compare} gives
\begin{align*}
 \Delta J+\Delta\Phi
 &=zS(z)+(P-1)G(z)
     +\sum_{i=2}^m\bigl(zS(y_i)-r^{j_i}G(y_i)\bigr)\\
 &=\sum_{i=2}^m\bigl(zS(y_i)+V_{j_i}(z)-r^{j_i}G(y_i)\bigr)\\
 &\ge0.
\end{align*}
Here \(\Delta J=z(S(z)+\sum_{i=2}^m S(y_i))\).

The initial potential is \(AM\). Indeed, \(G(0)=M\) and the
increment \(r^j\) appears in exactly \(j\) of the weights. Every
frontier tends to infinity by finiteness of \(J\). As
\(y\to\infty\), we have \(V(y)\to0\) and
\[
 yS(y)\le 2\int_{y/2}^y S(t)\,dt\longrightarrow0 .
\]
Thus the potential tends to zero. Summing over finite prefixes and
taking the limit proves \(J\ge AM\).

For equality, fix the phase and order in \eqref{eq:plan}. The plan
has finite cost by \eqref{eq:finite}. At step \(n\), the ray in
slot \(i\ge2\) is due in \(i-1\) steps, so its preceding visit
would have index \(n+i-1-m=n-j_i\). If \(n\ge j_i\), then
\(z=r^{j_i}y_i\), giving equality in \eqref{eq:compare}. If
\(n<j_i\), then \(y_i=0\) and \(z=r^{n+U}<r^{j_i}\). In this
case \(S(0)=S(t/r^{j_i})=1\) for \(0\le t\le z\), so the integral
in \eqref{eq:compare} again vanishes. All step inequalities are
therefore equalities, including those before the first full cycle.
\end{proof}

\section{Randomized strategies and the critical slope}\label{sec:finish}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The slope range follows from \eqref{eq:base}, and
\eqref{eq:phase} gives attainment of the proposed cost. To prove
the lower bound, take any randomized strategy satisfying
\eqref{eq:guarantee} with finite \(\alpha\) and \(b\).
For \(1<r<r_m\), draw the independent pair \(K,Y\) of
Section~\ref{sec:order} independently of the strategy. Use the
sequence representation \eqref{eq:meas}, extended to \(y=1\)
by the first-visit rule. For each fixed plan,
\eqref{eq:J} and Proposition~\ref{prop:bayes} give
\(\E_{K,Y} H(K,Y)\ge AM/m\).

Averaging also over the seed and using monotonicity in the threshold,
we obtain, for every \(\varepsilon>0\),
\begin{equation}\label{eq:shift}
 \frac{AM}{m}\le \E H(K,Y)
 \le \E H(K,Y+\varepsilon)
 \le \alpha(M-1+\varepsilon)+b.
\end{equation}
The last inequality applies \eqref{eq:guarantee} only to thresholds
strictly greater than \(1\). Joint measurability and nonnegativity in
\eqref{eq:meas} justify both orders of integration by Tonelli's
theorem. We take the limit only in the scalar upper bound in
\eqref{eq:shift}. In particular, even if zero-radius excursions are
allowed, we need no convergence of \(H(k,1+\varepsilon)\) to the
formal \(H(k,1)\).

Letting \(\varepsilon\downarrow0\) and using
\eqref{eq:targetvalue} gives the family of lower bounds
\begin{equation}\label{eq:support}
 b\ge \frac{AM}{m}-\alpha(M-1)
   = b(r)+\bigl(\alpha(r)-\alpha\bigr)(M-1),
 \qquad 1<r<r_m .
\end{equation}
For \(\alpha=\alpha(r)\) this proves the required interior bound.

Set \(\astar=\alpha(r_m)\). If \(\alpha=\astar\), the last term
in \eqref{eq:support} is nonnegative for each \(r<r_m\), so
\(b\ge b(r)\). Continuity as \(r\uparrow r_m\) gives
\(b\ge b(r_m)\). If \(\alpha<\astar\), then
\(\alpha(r)-\alpha\ge\astar-\alpha>0\), while
\[
 M=\frac{m}{P-LA}\longrightarrow+\infty
 \qquad\text{as }r\uparrow r_m
\]
by \eqref{eq:base}. Hence \eqref{eq:support} precludes any finite
\(b\) below the critical slope.
\end{proof}

\subsection{Shape of the frontier}

The mean of the threshold distribution has a direct interpretation
as the rate at which the optimal additive coefficient changes.

\begin{corollary}\label{cor:shape}
On \(c>c(r_m)\), the function \(B_m\) is strictly decreasing and
strictly convex. For \(1<r<r_m\),
\[
 B_m'(c(r))=-\frac{M-1}{2},\qquad M=\frac{m}{P-LA}.
\]
The derivative tends to \(-\infty\) as \(c\downarrow c(r_m)\), and
\(\lim_{c\to\infty} B_m(c)=(m-1)/2\).
\end{corollary}

\begin{proof}
Since \(c(r)=1+2\alpha(r)\), the derivative follows from
\eqref{eq:frontier} and \eqref{eq:tangent}. By \eqref{eq:base},
\(P-LA\) decreases strictly from \(m\) to \(0\) as \(r\) increases
from \(1\) to \(r_m\). Thus \(M\) increases strictly from \(1\) to
\(+\infty\) while \(c(r)\) decreases. Hence the derivative is
negative and strictly increasing in \(c\), with the claimed limit
at the critical slope.
Finally,
\[
 \lim_{r\downarrow1} b(r)
 =\frac1m\sum_{j=1}^{m-1}\lim_{L\downarrow0}\frac{e^{jL}-1}{L}
 =\frac1m\sum_{j=1}^{m-1}j=\frac{m-1}{2}.
 \qedhere
\]
\end{proof}

The limiting value has a simple search interpretation. For a fixed
plan visiting every ray, list the rays in order of first visit.
A target on the \(i\)th ray in this list forces at least \(i-1\)
failed excursions, each costing at least \(d\). Averaging over a
uniform ray gives at least \((m-1)d/2\) in failed costs at every
positive distance. The same bound holds after averaging over the
searcher's seed. As \(D\downarrow0\) it forces \(b\ge(m-1)/2\)
for any finite \(c\). The frontier approaches this bound as the
allowed multiplicative coefficient grows.

\bibliographystyle{plain}
\bibliography{refs}

\end{document}